\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[a4paper,margin=1.2in]{geometry}
\usepackage{amssymb,amsmath,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{aliascnt}
\usepackage{cleveref}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Cl}{Cl}

\DeclareMathOperator{\Sel}{Sel}

\DeclareMathOperator{\loc}{loc}
\DeclareMathOperator{\lcm}{lcm}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Qbar}{\overline{\Q}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\fp}{\mathfrak{p}}
\newcommand{\fq}{\mathfrak{q}}
\newcommand{\fl}{\mathfrak{l}}
\newcommand{\ns}{\mathrm{ns}}
\newcommand{\Xns}[1]{X_{\ns}^+(#1)}
\newcommand{\Jhat}{\widehat{J}}
\newcommand{\lmfdbec}[3]{\href{https://www.lmfdb.org/EllipticCurve/Q/#1/#2/#3}{#1.#2#3}}

\newcommand{\repocommit}{c12c8c3705ed0b6b52254df69bd5ffe84542d568}
\newcommand{\reposhort}{c12c8c3}
\newcommand{\gitlink}[2]{\href{https://github.com/F-Najman/Xns-121-/blob/\repocommit/#1}{#2}}
\newcommand{\githubbare}[1]{\href{https://github.com/F-Najman/Xns-121-/blob/\repocommit/#1}{\path{#1}}}

\newtheorem{theorem}{Theorem}[section]
\newcommand{\sharedtheorem}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}

\title[Rational points on $\Xns{121}$]{Rational points on the non-split Cartan modular curve of level $121$}
\author{Santiago Arango-Pi\~neros}
\address{Department of Mathematics, University of Massachusetts Amherst, Amherst, MA 01003, USA}
\email{santiago.arango.pineros@gmail.com}

\author{Filip Najman}
\address{University of Zagreb Faculty of Science, Department of Mathematics,
Bijeni\v cka cesta 30, 10000 Zagreb, Croatia}
\email{fnajman@math.hr}

\author{David Zureick-Brown}
\address{Department of Mathematics, Amherst College, 31 Quadrangle Dr., Amherst, MA 01002, USA}
\email{dzureickbrown@amherst.edu}

\thanks{F.N.\ was supported by the Croatian Science Foundation under the project no.\ IP-2022-10-5008, by the project ``Implementation of cutting-edge research and its application as part of the Scientific Center of Excellence for Quantum and Complex Systems, and Representations of Lie Algebras'', PK.1.1.10.0004, co-financed by the European Union through the European Regional Development Fund -- Competitiveness and Cohesion Programme 2021--2027, and by the European Union -- NextGenerationEU through the National Recovery and Resilience Plan 2021--2026, via an institutional grant of the University of Zagreb Faculty of Science, IK IA 1.1.3, Impact4Math.}

\begin{document}

\begin{abstract}
We show that the modular curve $\Xns{121}$, attached to the normalizer of a non-split Cartan subgroup of $\GL_2(\Z/121\Z)$, has exactly $7$ rational points, all of them CM points. Together with the work of Rouse, Sutherland and Zureick-Brown, this completes the classification of the possible $11$-adic images of Galois of elliptic curves over $\Q$ without complex multiplication. We do not use a model of $\Xns{121}$, which has genus $511$. Instead we use the map $\Xns{121}\rightarrow \Xns{11}$, whose target is an elliptic curve of rank $1$, a descent with the cusps of $\Xns{11}$ and a Mordell-Weil sieve to reduce the problem to $7$ hyperelliptic curves of genus $5$ over a number field of degree $15$. We deal with these curves by a version of Stoll's Selmer group Chabauty method for the isogeny $1-\zeta_{11}$ of their Jacobians.
\end{abstract}

\maketitle

\section{Introduction}

Let $E$ be an elliptic curve over $\Q$ without complex multiplication (CM) and let $\ell$ be a prime. Serre \cite{Serre72} proved that the image of the $\ell$-adic Galois representation $\rho_{E,\ell^\infty}\colon G_\Q\rightarrow \GL_2(\Z_\ell)$ is open, and that the mod $\ell$ representation $\overline\rho_{E,\ell}$ is surjective for all but finitely many $\ell$. He asked whether the primes $\ell$ for which $\overline\rho_{E,\ell}$ is not surjective can be bounded independently of $E$, and it is expected that over $\Q$ the bound $37$ suffices (see \cite{Zywina15}). For $\ell>37$, by the work of Mazur \cite{Mazur78}, Serre \cite{Serre72} and Bilu, Parent and Rebolledo \cite{BPR13}, if $\overline\rho_{E,\ell}$ is not surjective, then its image is contained in the normalizer of a non-split Cartan subgroup of $\GL_2(\F_\ell)$, so this question becomes the question whether the modular curves $\Xns{\ell}$ have non-CM rational points.

Rouse, Sutherland and Zureick-Brown \cite{RSZB22} determined, for every prime $\ell$, the possible $\ell$-adic images of non-CM elliptic curves over $\Q$, apart from the images contained in the normalizer of a non-split Cartan subgroup of level $\ell\geq 19$ and apart from the images corresponding to rational points on finitely many explicit modular curves, whose rational points they could not determine: the curves $\Xns{N}$ for $N=27, 25, 49, 121$, and two curves of level $49$ and genus $9$ (see \cite[Theorem 1.6]{RSZB22}). Balakrishnan, Betts, Hast, Jha and M\"uller \cite{BBHJM25} have since determined the rational points on $\Xns{27}$, Furio and Lombardo \cite{FL25} the rational points on $\Xns{49}$, and Arango-Pi\~neros and Zureick-Brown \cite{APZB26} showed that the two curves of level $49$ and genus $9$ have no non-CM rational points. The curve $\Xns{121}$ has genus $511$, and Rouse, Sutherland and Zureick-Brown did not compute a model of it. Using the map $\varphi:\Xns{121}\rightarrow \Xns{11}$ to an elliptic curve of rank $1$, they showed with a Mordell-Weil sieve that a non-CM rational point on $\Xns{121}$ would map to a multiple $kP$ of a generator $P$ with $|k|\geq \lcm(1,2,\ldots,233)$, and hence its $j$-invariant would have height roughly $10^{7.92\cdot 10^{202}}$ (see \cite[Section 9.2]{RSZB22}).

In this paper we determine the rational points on $\Xns{121}$. Our main result is the following theorem.

\begin{theorem}\label{thm:main}
The modular curve $\Xns{121}$ has exactly $7$ rational points. All of them are CM points, one for each of the discriminants
$$D\in\{-3,-4,-12,-16,-27,-67,-163\}.$$
\end{theorem}

Note that these are all the discriminants of imaginary quadratic orders of class number $1$ in which $11$ is inert, so the rational points on $\Xns{121}$ are the ones that the theory of complex multiplication predicts. We obtain the following corollary.

\begin{corollary}\label{cor:images}
Let $E/\Q$ be an elliptic curve without CM. Then $\rho_{E,121}(G_\Q)$ is not contained in a conjugate of the normalizer of a non-split Cartan subgroup of $\GL_2(\Z/121\Z)$. Hence $\rho_{E,11^\infty}(G_\Q)$ is one of the groups described in \cite[Theorem 1.6 (i) and (ii)]{RSZB22}.
\end{corollary}

\begin{proof}
If $\rho_{E,121}(G_\Q)$ were contained in such a group, then $j(E)$ would be the $j$-invariant of a non-CM rational point on $\Xns{121}$, contradicting \Cref{thm:main}. The second statement now follows from \cite[Theorem 1.6]{RSZB22}, as for $\ell=11$ we have just excluded case (iii) of that theorem, and case (iv) occurs only for $\ell=7$.
\end{proof}

Thus the $11$-adic images of Galois of non-CM elliptic curves over $\Q$ are now completely determined. Of the curves listed in \cite[Theorem 1.6]{RSZB22}, this leaves only $\Xns{25}$. While writing this paper, we became aware that Eray Karab\i y\i k has determined the rational points on $\Xns{25}$ (private communication).

We now describe our methods. We never use a model of $\Xns{121}$. The only information about $\Xns{121}$ that we use is the moduli interpretation of the map $\varphi\colon \Xns{121}\rightarrow \Xns{11}$ of degree $121$, at the cusps and at the CM points. The curve $\Xns{11}$ is the elliptic curve
$$E\colon y^2+y=x^3-x^2-7x+10$$
of rank $1$, with $E(\Q)=\Z G$, where $G=(4,5)$. Its $5$ cusps are defined over $K=\Q(\zeta_{11})^+$, the maximal real subfield of $\Q(\zeta_{11})$, and they are points of order $11$ on $E$. The proof has three steps.

The first step is a descent with the cusps. If $\xi\in \Xns{121}(\Q)$, then for every prime $\fq$ of $K$ not above $11$ and every cusp $c$ of $\Xns{11}$, the point $\varphi(\xi)\in E(\Q)$ is congruent to $c$ modulo $\fq^i$ only if it is congruent to $c$ modulo $\fq^{11\lceil i/11\rceil}$, i.e.\ the intersection number of $\varphi(\xi)$ and $c$ at $\fq$ is divisible by $11$ (\Cref{lem:tate,lem:cusp_valuations}). This is the analogue for $\Xns{121}$ of the condition, used by Schoof and Tzanakis \cite{ST12} to determine the points on $\Xns{11}$ with integral $j$-invariant, that $\varphi(\xi)$ does not meet the cusps at all. It follows that certain functions on $E$ whose divisors are supported on the cusps and the origin take values in the finite group $K(S,11)$, where $S$ consists of the prime of $K$ above $11$. A Mordell-Weil sieve with $6$ primes then shows that $\varphi(\xi)=nG$ with $n\equiv n_0\pmod{4356}$ for some $n_0\in\{-2,\ldots,4\}$, and determines the values of these functions modulo $11$-th powers (\Cref{prop:sieve}). The $7$ values of $n_0$ correspond to the $7$ CM points, and since $121$ divides $4356$, it follows that $n-n_0$ is divisible by $121$.

The second step reduces the problem to curves of genus $5$ (\Cref{sec:genus5}). The values from the first step show that $x(nG-3s)=\alpha+\delta_{n_0}w^{11}$ with $w\in K$, where $s\in E(K)$ is a cusp and $\alpha,\delta_{n_0}\in K$ are explicit. Combined with a $2$-descent on $E$ over a cubic extension $L$ of $K$, this gives a point on one of $7$ hyperelliptic curves $\eta Y^2=X^{11}+b^2$ of genus $5$ over $L$, which is a number field of degree $15$. The CM point gives the point with $w=1$.

The third step deals with these curves. Over $F=L(\zeta_{11})$ their Jacobians $J$ have the automorphism $\sigma$ induced by $X\mapsto \zeta_{11} X$, and $\lambda=1-\sigma$ is an isogeny of degree $11$. We use the idea of Stoll's \textit{Selmer group Chabauty} \cite[Theorem 2.1 and Remark 2.2]{Stoll17} for the isogeny $\lambda$. Since $121$ divides $n-n_0$, the point $[P-P_0]\in J(F)$, where $P$ is the point coming from $\xi$ and $P_0$ the point coming from the CM point, is deep in the kernel of reduction at a prime $v$ above $11$. As long as a point is deep enough, its image under the local $\lambda$-Kummer map is $0$, and since the localization at $v$ of the $\lambda$-Selmer group turns out to be injective, the point is divisible by $\lambda$ in $J(F)$. Repeating this, we arrive at a point of the kernel of reduction whose leading term we know. Its image under the local Kummer map is not in the image of the Selmer group, which is a contradiction (\Cref{prop:odd,prop:even}).

The method works because the curves $Y^2=X^{11}+b^2$ have cuspidal reduction $Y^2=(X+\overline b^2)^{11}$ at the primes above $11$. As a consequence, the formal groups of their Jacobians at these primes are isomorphic to $\widehat{\mathbb G}_a^5$ via the formal logarithm (\Cref{lem:log}), and $\lambda$ acts diagonally in the logarithmic coordinates, so the repeated divisions by $\lambda$ can be followed explicitly. Note that our approach needs neither generators of the Mordell-Weil groups of the Jacobians (which have rank $5$ over $L$ for $3$ of the $7$ curves, see \Cref{rem:ranks}) nor a bound on the height of the points. We do not assume the Generalized Riemann Hypothesis (GRH). It is used only to find generators of groups of $S$-units, which are then shown to be correct unconditionally.

We fix our notation in \Cref{sec:notation} and prove \Cref{thm:main} in \Cref{sec:proof}. The computations are described in \Cref{sec:computations}.

All the code used in the paper can be found at
\begin{center} \url{https://github.com/F-Najman/Xns-121-} \end{center}

\subsection*{Data availability and reproducibility}
The repository contains the code, the logs and the certificates of all the computations in this paper, and a script that reruns all of them (in about $4$ minutes). This paper refers to the revision \texttt{\reposhort} of the repository, and the links in the paper point to this revision. The \texttt{README} file there lists, statement by statement, which script establishes each claim and which log it produced. In the digital form of this article, the words reporting a computation, such as ``we \gitlink{code/sieve_bruteforce.m}{compute}'', are hyperlinks to the script that carries it out.

\subsection*{AI disclosure and comments}
The mathematical content of this paper was produced by AI models. Anthropic's Claude Opus 5.5, OpenAI's GPT-6.1 Sol and GPT-6 Astra produced almost all of the mathematics of the first versions of the proofs and carried out the computations. Claude Opus 5.5 also reviewed these proofs, reran all the computations, independently reimplemented the sieve, the Selmer group computations for the even classes, the determination of the rational points above the CM points and the computation of the genus, checked the references, wrote the manuscript and organized the code repository. We have not yet fully checked the proofs.

\section{Notation and conventions}\label{sec:notation}

Throughout the paper $\zeta_{11}$ denotes a primitive $11$-th root of unity, and $\pi=1-\zeta_{11}$. For a number field $k$, a finite set $S$ of primes of $k$ and a prime $p$ we write
$$k(S,p)=\{a\in k^\times/k^{\times p} : v_{\fq}(a)\equiv 0 \pmod p \text{ for all primes } \fq\notin S\}.$$
This is a finite dimensional $\F_p$-vector space, which we write additively. If $k$ contains a primitive $p$-th root of unity and $\Cl(k)[p]=0$, then $\dim_{\F_p} k(S,p)=r_1+r_2+\#S$, where $(r_1,r_2)$ is the signature of $k$. For a finite extension $l$ of $\Q_p$ we denote by $v$ or $v_l$ the valuation of $l$ normalized by $v(l^\times)=\Z$, and by $\OO_l$ its ring of integers.

Let $\varepsilon=2$, which is not a square modulo $11$. The non-split Cartan subgroup $C_{\ns}(121)$ of $\GL_2(\Z/121\Z)$ is the group of invertible matrices of the form
$$\begin{pmatrix} a & \varepsilon b \\ b & a\end{pmatrix}, \quad a,b\in \Z/121\Z,$$
which is the unit group of the subring $\Z/121\Z[\sqrt\varepsilon]\simeq \Z_{11}[\sqrt \varepsilon]/(121)$ of the matrix ring, and its normalizer $N_{\ns}(121)$ is generated by $C_{\ns}(121)$ and $\begin{pmatrix}1&0\\0&-1\end{pmatrix}$. The modular curve $\Xns{121}$ is the modular curve attached to $N_{\ns}(121)$, and $\Xns{11}$ is defined in the same way. Since $-I\in N_{\ns}(121)$ and $\det N_{\ns}(121)=(\Z/121\Z)^\times$, for an elliptic curve $E'/\Q$ with $j(E')\neq 0,1728$ the $j$-invariant $j(E')$ is the image of a rational point on $\Xns{121}$ if and only if $\rho_{E',121}(G_\Q)$ is contained in a conjugate of $N_{\ns}(121)$ (see \cite[Proposition 3.3]{Zywina15}). More generally, the points of $\Xns{121}$ above $j(E')$ (for any $j(E')$) correspond to the subrings of $\End(E'[121])$ that are conjugate to $\Z/121\Z[\sqrt\varepsilon]$, modulo the action of $\Aut(E')$, and $G_\Q$ acts on them through $\rho_{E',121}$ (see \cite[Section 2.3]{RSZB22}).

We will denote by $\varphi\colon \Xns{121}\rightarrow \Xns{11}$ the natural map, which is of degree $121$.

For computations we use Magma \cite{magma}.

\section{The curve \texorpdfstring{$\Xns{11}$}{Xns+(11)} and the CM points}\label{sec:xns11}

Ligozat \cite{Ligozat77} showed (see \cite[Section 4]{ST12}) that $\Xns{11}$ is isomorphic to the elliptic curve
$$E\colon y^2+y=x^3-x^2-7x+10,$$
which is the curve 121b1 in Cremona's tables and \lmfdbec{121}{b}{2} in the LMFDB \cite{lmfdb}. We \gitlink{code/model.m}{compute} that $E(\Q)=\Z G$, where $G=(4,5)$ is a point of infinite order. We use the $j$-map $j\colon E\rightarrow \PP^1$ of degree $55$ from the LMFDB (the modular curve with label 11.55.1.b.1). It can be written as
$$j=\frac{\mathcal A(x)+\mathcal B(x)y}{u^{11}}, \quad u=(x-4)(y-5)-11,$$
where $\mathcal A,\mathcal B\in \Z[x]$ have degrees $27$ and $26$ and are given in \githubbare{code/compact_jmap.m}. Note that after the substitution $x\mapsto x+4$, $y\mapsto y+5$ the function $u$ becomes the function $xy-11$ which appears in \cite[Theorem 4.1]{ST12}.

Let $K=\Q(z)$, where $z^5+z^4-4z^3-3z^2+3z+1=0$. This is the field $\Q(\zeta_{11})^+$, and the unique prime $\fp$ of $K$ above $11$ is generated by $2-z$. Put
$$s=\left(-z^4-z^3+2z^2+3z+3,\ -2z^4-4z^3+6z^2+11z+1\right)\in E(K)$$
and let $R=\{1,3,4,5,9\}$ be the set of non-zero squares modulo $11$.

\begin{proposition}\label{prop:cusps}
\begin{itemize}
\item[a)] The point $s$ has order $11$, the cusps of $E\simeq \Xns{11}$ are the $5$ points $rs$, $r\in R$, and the function $j$ has a pole of order $11$ at each cusp. The divisor of $u$ is $\sum_{r\in R}(rs)-5(O)$.
\item[b)] For every $r\in R$, the element $(\mathcal A+\mathcal By)(rs)\in K$ is a unit at all the primes of $K$ not above $11$.
\item[c)] For $n\in\{-2,\ldots,4\}$ the point $nG$ is the unique rational point of $E$ above $j(nG)$, and $j(nG)$ is the $j$-invariant of the CM order of discriminant $D$ given in \Cref{tab:cm}.
\end{itemize}
\end{proposition}

\begin{proof}
We \gitlink{code/sieve_bruteforce.m}{compute} a) and b), and we \gitlink{code/cm_lifts.m}{compute} c) (see also \githubbare{code/model.m}).
\end{proof}

\begin{table}[ht]
\centering
\caption{The points $nG$ with $n\in\{-2,\ldots,4\}$ and the corresponding CM points.}
\label{tab:cm}
\begin{tabular}{rlrr}
\toprule
$n$ & $nG$ & $D$ & $j(nG)$\\
\midrule
$-2$ & $(2,-1)$ & $-27$ & $-2^{15}\cdot 3\cdot 5^3$\\
$-1$ & $(4,-6)$ & $-16$ & $2^3\cdot 3^3\cdot 11^3$\\
$0$ & $O$ & $-12$ & $2^4\cdot 3^3\cdot 5^3$\\
$1$ & $(4,5)$ & $-67$ & $-2^{15}\cdot 3^3\cdot 5^3\cdot 11^3$\\
$2$ & $(2,0)$ & $-4$ & $2^6\cdot 3^3$\\
$3$ & $(5/4,7/8)$ & $-3$ & $0$\\
$4$ & $(-2,3)$ & $-163$ & $-2^{18}\cdot 3^3\cdot 5^3\cdot 23^3\cdot 29^3$\\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}
We \gitlink{code/genus.m}{compute}, from the action of $\SL_2(\Z)$ on the cosets of $N_{\ns}(121)$ in $\GL_2(\Z/121\Z)$, that $\varphi\colon \Xns{121}\rightarrow \Xns{11}$ has degree $121$ and that $\Xns{121}$ has $55$ cusps, $67$ elliptic points of order $2$, $1$ elliptic point of order $3$ and genus $511$, in agreement with \cite[Table 2]{RSZB22}.
\end{remark}

\begin{lemma}\label{lem:cm_criterion}
Let $\OO$ be an imaginary quadratic order in which $11$ is inert, let $E_0/\Q$ be an elliptic curve with CM by $\OO$, and let $A_0\subset\End(E_0[121])$ be the image of $\OO$, and put $\overline A_0=A_0/11A_0\simeq\F_{121}$. Let $\xi_0$ be the point of $\Xns{121}$ given by $A_0$. Let $g\in\F_{121}^\times$ with $g^{5\#\OO^\times}\neq 1$, and suppose that an element of $G_\Q$ acts on $E_0[121]$ through an element of $A_0^\times$ whose image in $\overline A_0$ is $g$. Then $\xi_0$ is the only point of $\Xns{121}$ above $\varphi(\xi_0)$ which is fixed by this element.
\end{lemma}

\begin{proof}
The points of $\Xns{121}$ above $\varphi(\xi_0)$ correspond to the subrings $A\subset \End(E_0[121])$ conjugate to $A_0$ with $A\equiv A_0 \pmod{11}$, modulo the action of $\Aut(E_0)=\OO^\times$. For $c\in\overline A_0$ write $\overline c=c^{11}$ for its conjugate. Then $M_2(\F_{11})=\overline A_0\oplus \overline A_0\iota$ for some $\iota$ with $\iota c\iota^{-1}=\overline c$ for $c\in \overline A_0$. Every such $A$ is of the form $(1+11X)A_0(1+11X)^{-1}$, where $X$ is a lift of an element of $\overline A_0\iota\simeq M_2(\F_{11})/\overline A_0$ (as the normalizer of $A_0$ surjects onto the normalizer of $\overline A_0$), and this element is uniquely determined by $A$, since $(1+11X)A_0(1+11X)^{-1}=A_0$ if and only if $X$ commutes with $\overline A_0$ modulo $11$. If $h\in A_0^\times$ has image $c\in\overline A_0$, then $h(1+11X)A_0(1+11X)^{-1}h^{-1}$ corresponds to $cXc^{-1}$, and for $X=y\iota$ with $y\in \overline A_0$ we have $cXc^{-1}=(c/\overline c)X$.

It follows that a point corresponding to $X\neq 0$ is fixed by an element of $G_\Q$ acting through an element of $A_0^\times$ with image $g$ only if $g/\overline g=u/\overline u$ for some $u\in \OO^\times$. Since $\overline u=u^{11}$ and $\OO^\times$ is cyclic of order $\#\OO^\times\in\{2,4,6\}$, the elements $u/\overline u=u^{-10}$ form the group of $(\#\OO^\times/2)$-th roots of unity, and $g/\overline g=g^{-10}$. Hence this happens only if $g^{5\#\OO^\times}=1$, which is not the case.
\end{proof}

\begin{lemma}\label{lem:cm_lifts}
Let $n_0\in\{-2,\ldots,4\}$. There is exactly one rational point on $\Xns{121}$ above $n_0G$, and it is a CM point with discriminant $D$ as in \Cref{tab:cm}.
\end{lemma}

\begin{proof}
Let $E_0/\Q$ be an elliptic curve with $j(E_0)=j(n_0G)$. It has CM by the order $\OO$ of discriminant $D$, and $11$ is inert in $\OO$. The subring $A_0=\OO/121\OO$ of $\End(E_0[121])$ is conjugate to $\Z/121\Z[\sqrt\varepsilon]$, and it is normalized by $\rho_{E_0,121}(G_\Q)$, since $G_{\Q(\sqrt D)}$ acts through $A_0^\times$ and complex conjugation acts on $\OO$ as the non-trivial automorphism. Hence $A_0$ gives a rational point $\xi_0$ on $\Xns{121}$ above $j(E_0)$. Its image in $\Xns{11}$ is a rational point above $j(E_0)$, so it is $n_0G$ by \Cref{prop:cusps} c).

For each $n_0$ we find a prime $p$ which splits in $\Q(\sqrt D)$ such that the Frobenius element $g\in \F_{121}$ of $p$, a root of $x^2-a_p(E_0)x+p$, satisfies $g^{5\#\OO^\times}\neq 1$. The primes are $p=7,5,7,5,7,17,41$ for $D=-3,-4,-12,-16,-27,-67,-163$, respectively (see \githubbare{code/cm_lifts.m}). Note that this condition does not depend on the choice of $E_0$, as a twist changes $g$ by an element of $\OO^\times$. A Frobenius element at $p$ acts on $E_0[121]$ through an element of $A_0^\times$ with image $g$ in $\F_{121}$, so by \Cref{lem:cm_criterion} the point $\xi_0$ is the only rational point above $n_0G$.
\end{proof}

\section{Descent with the cusps}\label{sec:descent}

\begin{lemma}\label{lem:unipotent}
Let $a\in\Z/121\Z$. If the matrix $\begin{pmatrix}1&a\\0&1\end{pmatrix}$ is conjugate in $\GL_2(\Z/121\Z)$ to an element of $N_{\ns}(121)$, then $a=0$.
\end{lemma}

\begin{proof}
Let $U=\begin{pmatrix}1&a\\0&1\end{pmatrix}$. Suppose first that $11\nmid a$. Then $U$ reduces to an element of order $11$ of a conjugate of $N_{\ns}(11)$, which is impossible as $\#N_{\ns}(11)=240$. Suppose now that $a=11a'$ with $11\nmid a'$. Then $U=I+11M$ with $M=\begin{pmatrix}0&a'\\0&0\end{pmatrix}$, which is non-zero and nilpotent modulo $11$. Since $U\equiv I \pmod{11}$, and the elements of $N_{\ns}(121)$ not in $C_{\ns}(121)$ are not congruent to $I$ modulo $11$, a conjugate of $U$ lies in the kernel $I+11\cdot \F_{11}[\sqrt\varepsilon]$ of the reduction $C_{\ns}(121)\rightarrow C_{\ns}(11)$. This is impossible, as $\F_{11}[\sqrt\varepsilon]\simeq \F_{121}$ contains no non-zero nilpotent elements.
\end{proof}

\begin{lemma}\label{lem:tate}
Let $\xi\in \Xns{121}(\Q)$ be a non-cuspidal point and let $p\neq 11$ be a prime with $v_p(j(\xi))<0$. Then $121$ divides $v_p(j(\xi))$.
\end{lemma}

\begin{proof}
Let $E'/\Q$ be an elliptic curve with $j(E')=j(\xi)$. Since $v_p(j(E'))<0$, we have $j(E')\neq 0,1728$, so $\rho_{E',121}(G_\Q)$ is contained in a conjugate of $N_{\ns}(121)$. Over $\Q_p$, the curve $E'$ is a quadratic twist of a Tate curve with parameter $q$ satisfying $v_p(q)=-v_p(j(\xi))$. As $p\neq 11$, inertia at $p$ acts on the $121$-torsion of the Tate curve through the matrices $\begin{pmatrix}1&a\\0&1\end{pmatrix}$, $a\in v_p(q)\Z/121\Z$, and all of these occur. Since the twist changes the action by $\pm 1$, the image of inertia contains $\pm\begin{pmatrix}1&v_p(q)\\0&1\end{pmatrix}$, and hence its square $\begin{pmatrix}1&2v_p(q)\\0&1\end{pmatrix}$. By \Cref{lem:unipotent}, $121$ divides $2v_p(q)$, and hence $v_p(q)$.
\end{proof}

We denote by $t=x/y$ the usual parameter of $E$ at $O$. For a prime $\fq$ of $K$ not above $11$, the curve $E$ has good reduction at $\fq$. For points $P,Q\in E(K)$ we denote by $(P\cdot Q)_\fq$ the intersection number of the sections $P$ and $Q$ on the smooth model of $E$ over $\OO_{K,\fq}$ (the largest integer $i$ such that $P\equiv Q$ modulo $\fq^i$).

\begin{lemma}\label{lem:cusp_valuations}
Let $\fq$ be a prime of $K$ not above $11$ and let $P\in E(K)$ be a point which is not a cusp. If $P$ does not meet a cusp at $\fq$, then $v_\fq(j(P))\geq 0$. If $P$ meets the cusp $rs$ at $\fq$ for some $r\in R$, then $v_\fq(j(P))=-11(P\cdot rs)_\fq$.
\end{lemma}

\begin{proof}
The functions $x$, $y$, $u$, $\mathcal A(x)$ and $\mathcal B(x)$ have integral Laurent expansions in $t$, and the leading coefficient of $u$ is $\pm 1$. Hence the divisor of $u$ on the smooth model of $E$ over $\OO_{K,\fq}$ has no vertical component, and it is equal to $\sum_{r\in R}(rs)-5(O)$ by \Cref{prop:cusps} a). The cusps are distinct modulo $\fq$, since they differ by points of order $11$. The expansion of $j=(\mathcal A(x)+\mathcal B(x)y)t^{55}/(ut^5)^{11}$ at $O$ is integral, so $v_\fq(j(P))\geq 0$ if $P\equiv O \pmod \fq$. Otherwise $P$ is $\fq$-integral, $v_\fq(u(P))=\sum_{r\in R} (P\cdot rs)_\fq$, and if $P$ meets the cusp $rs$, then $(\mathcal A+\mathcal By)(P)\equiv (\mathcal A+\mathcal By)(rs)\pmod \fq$ is a $\fq$-unit by \Cref{prop:cusps} b). The lemma follows.
\end{proof}

For $m\in\{1,2,3\}$ and $r\in R$ let $a_{m,r}\in\{1,\ldots,10\}$ be such that $a_{m,r}\equiv r^m\pmod{11}$. We have $\sum_{r\in R}a_{m,r}=22$ and $\sum_{r\in R}a_{m,r}r\equiv \sum_{r\in R}r^{m+1}\equiv 0\pmod{11}$, so the divisors
$$\sum_{r\in R}a_{m,r}(rs)-22(O) \quad\text{and}\quad 11(s)-11(O)$$
are principal. Let $f_1,f_2,f_3$ and $f_T$ be the functions in $K(E)$ with these divisors, normalized by the condition that the leading coefficient of their expansions in $t$ is $1$. We will need the following well-known lemma.

\begin{lemma}\label{lem:hom}
Let $k$ be a field of characteristic $0$, $E'/k$ an elliptic curve, $t_0$ a parameter of $E'$ at $O$, $T_0\in E'(k)$ a point of order $m$, and $f\in k(E')$ a function with divisor $m(T_0)-m(O)$ such that the leading coefficient of the expansion of $f$ in $t_0$ is in $k^{\times m}$. Then the map $E'(k)\setminus\{O,T_0\}\rightarrow k^\times/k^{\times m}$, $P\mapsto f(P)k^{\times m}$, extends to a homomorphism $E'(k)\rightarrow k^\times/k^{\times m}$.
\end{lemma}

\begin{proof}
Multiplying $f$ by an $m$-th power, we may assume that the leading coefficient of $f$ is $1$. The divisor $[m]^*(T_0)-[m]^*(O)$ is defined over $k$ and principal, so it is the divisor of some $g\in k(E')$, and $g^m=cf\circ[m]$ for some $c\in k^\times$. Since $g$ has a simple pole at $O$ and $f\circ [m]$ has the leading coefficient $m^{-m}$, it follows that $c\in k^{\times m}$, so we may choose $g$ such that $g^m=f\circ[m]$. Let $P\in E'(k)\setminus\{O,T_0\}$ and $Q\in E'(\overline k)$ with $mQ=P$. Then $f(P)=g(Q)^m$, and for $\tau\in G_k$ we have
$$\frac{\tau(g(Q))}{g(Q)}=\frac{g(Q+Q_\tau)}{g(Q)}=e_m(Q_\tau,T_0),\quad\text{where } Q_\tau=\tau(Q)-Q\in E'[m]$$
and $e_m$ is the Weil pairing (see \cite[Section III.8]{Silverman}). Hence the image of $f(P)$ in $H^1(k,\boldsymbol\mu_m)\simeq k^\times/k^{\times m}$ is the image of the Kummer class of $P$ under the map $H^1(k,E'[m])\rightarrow H^1(k,\boldsymbol\mu_m)$ induced by the $G_k$-equivariant homomorphism $e_m(\cdot,T_0)$, and the lemma follows.
\end{proof}

\begin{corollary}\label{cor:integral}
Let $\xi\in \Xns{121}(\Q)$ and $P=\varphi(\xi)$. Then $P\in E(\Q)$, and if $P\neq O$, then $f_m(P)\in K(S,11)$ for $m\in\{1,2,3\}$, where $S=\{\fp\}$.
\end{corollary}

\begin{proof}
The cusps of $\Xns{121}$ map to cusps of $\Xns{11}$, which are not rational, so $\xi$ is not a cusp. Let $\fq$ be a prime of $K$ not above $11$. By the normalization, the divisor of $f_m$ on the smooth model of $E$ over $\OO_{K,\fq}$ has no vertical component, so
$$v_\fq(f_m(P))=\sum_{r\in R}a_{m,r}(P\cdot rs)_\fq-22(P\cdot O)_\fq.$$
If $(P\cdot rs)_\fq>0$, then $v_\fq(j(P))=-11(P\cdot rs)_\fq$ by \Cref{lem:cusp_valuations}, and as $11$ is the only prime that ramifies in $K$, $121$ divides $v_p(j(\xi))=v_\fq(j(P))$ by \Cref{lem:tate}, where $p$ is the rational prime below $\fq$. It follows that $11$ divides $(P\cdot rs)_\fq$, and $v_\fq(f_m(P))\equiv 0\pmod{11}$.
\end{proof}

For $P\in E(\Q)$ with $f_m(P)\in K(S,11)$ we denote by $\gamma_m(P)\in K(S,11)$ the class of $f_m(P)$, and we put $\gamma_m(O)=0$. The group $K(S,11)$ has dimension $5$, with basis $2-z$ and the fundamental units of $K$.

Let $\fl$ be a prime of $K$ not above $11$ such that $11$ divides $\#\F_\fl^\times$, where $\F_\fl$ is the residue field of $\fl$. Fixing a primitive $11$-th root of unity in $\F_\fl$, the $11$-th power residue symbol defines a homomorphism $\chi_\fl\colon \F_\fl^\times\rightarrow \F_{11}$, and since every element of $K(S,11)$ has a representative which is a unit at $\fl$, also a linear map $\chi_\fl\colon K(S,11)\rightarrow \F_{11}$.

\begin{lemma}\label{lem:residue}
Let $\fl$ be a prime of $K$ not above $11$ such that $11$ divides $\#\F_\fl^\times$, let $m\in\{1,2,3\}$, and let $P\in E(\Q)$ be such that $f_m(P)\in K(S,11)$ or $P=O$. Denote by $\overline P$ the reduction of $P$ modulo $\fl$.
\begin{itemize}
\item[a)] If $\overline P$ is neither $O$ nor the reduction of a cusp, then $\chi_\fl(\gamma_m(P))=\chi_\fl(\overline f_m(\overline P))$, where $\overline f_m$ is the reduction of $f_m$ modulo $\fl$.
\item[b)] If $\overline P=O$, then $\chi_\fl(\gamma_m(P))=0$.
\end{itemize}
\end{lemma}

\begin{proof}
Part a) is clear, as $f_m(P)$ is a unit at $\fl$. For b) we may assume $P\neq O$. Then $t(P)$ has positive valuation at $\fl$, and since $f_m t^{22}$ is a power series in $t$ with $\fl$-integral coefficients and constant term $1$, we have $f_m(P)=t(P)^{-22}w$ with $w\equiv 1\pmod\fl$. The class $\gamma_m(P)$ is represented by $w=f_m(P)(t(P)^2)^{11}$, and $\chi_\fl(w)=0$.
\end{proof}

\begin{proposition}\label{prop:sieve}
Let $\xi\in \Xns{121}(\Q)$ and write $\varphi(\xi)=nG$. Then there exists $n_0\in\{-2,\ldots,4\}$ such that $n\equiv n_0\pmod{4356}$ and $\gamma_m(nG)=\gamma_m(n_0G)$ for $m\in\{1,2,3\}$.
\end{proposition}

\begin{proof}
Let $\ell\in\{23,53,353,3301,12101,15731\}$. All these primes split completely in $K$, except $53$, which is inert, and $11$ divides $\#\F_\fl^\times$ for every prime $\fl$ of $K$ above $\ell$. The orders of $G$ modulo these $6$ primes are $33$, $12$, $11$, $33$, $1089$ and $726$, respectively, and their least common multiple is $4356=2^2\cdot 3^2\cdot 11^2$. By \Cref{cor:integral} and \Cref{lem:residue}, for each prime $\fl$ above $\ell$ and each $m$, either $nG$ reduces modulo $\fl$ to a cusp, or $\chi_\fl(\gamma_m(nG))$ is a value which depends only on $n$ modulo the order of $G$ modulo $\ell$, and which we can compute. For a fixed residue class of $n$ modulo $4356$, these conditions, for all the $26$ primes $\fl$ above the $6$ primes $\ell$, form $3$ systems of linear equations over $\F_{11}$ for the coordinates of $\gamma_1(nG),\gamma_2(nG),\gamma_3(nG)$ in our basis of $K(S,11)$. We \gitlink{code/sieve_bruteforce.m}{compute} that for $n\not\equiv -2,\ldots,4\pmod{4356}$ at least one of these systems has no solution, and that for $n\equiv n_0\pmod{4356}$ with $n_0\in\{-2,\ldots,4\}$ each of the $3$ systems has a unique solution, equal to the coordinates of $\gamma_m(n_0G)$.
\end{proof}

\begin{remark}
\Cref{lem:residue} b) is essential here. If we do not use it, and impose no condition at the primes $\fl$ at which $nG$ reduces to $O$, then the same $6$ primes leave $10$ residue classes modulo $4356$, namely those of $-396,-2,-1,0,1,2,3,4,1782$ and $2178$ (see \githubbare{code/sieve_bruteforce.m}).
\end{remark}

Put $\alpha=x(2s)=z^4-z^3-3z^2+3z+2$ and, for $n_0\in\{-2,\ldots,4\}$,
$$\delta_{n_0}=x(n_0G-3s)-\alpha\in K^\times.$$

\begin{corollary}\label{cor:descent}
Let $\xi\in \Xns{121}(\Q)$, $\varphi(\xi)=nG$, and let $n_0$ be as in \Cref{prop:sieve}. Then there is a $w\in K^\times$ such that
\begin{equation}\label{eq:descent}
x(nG-3s)=\alpha+\delta_{n_0}w^{11}.
\end{equation}
We have $w=1$ if and only if $n=n_0$.
\end{corollary}

\begin{proof}
We \gitlink{code/setup.m}{compute} that there is a function $h\in K(E)$, with divisor supported on the cusps and $O$, such that
$$\frac{x(P-3s)-\alpha}{x(3s)-\alpha}=f_1^7f_2^{10}f_3^6f_T^3h^{11}$$
as functions of $P\in E$, and that both sides take the value $1$ at $O$. The left-hand side has divisor $(s)+(5s)-2(3s)$. The function $f_T$ satisfies the conditions of \Cref{lem:hom} with $m=11$ and the parameter $t$, and since $11$ divides $n-n_0$, the classes of $f_T(nG)$ and $f_T(n_0G)$ in $K^\times/K^{\times 11}$ are equal (if $n_0=0$, the class of $f_T(nG)$ is trivial). Evaluating the identity at $nG$ and at $n_0G$ (and taking leading coefficients at $O$ if one of them is $O$), and using \Cref{prop:sieve}, we obtain that $x(nG-3s)-\alpha$ and $x(n_0G-3s)-\alpha=\delta_{n_0}$ have the same class modulo $K^{\times 11}$. Note that $x(nG-3s)\neq \alpha$, as $nG-3s\neq \pm 2s$.

Finally, $w=1$ if and only if $nG-3s=\pm(n_0G-3s)$. As $6s\notin E(\Q)$, this happens only if $n=n_0$.
\end{proof}

\section{The curves of genus \texorpdfstring{$5$}{5}}\label{sec:genus5}

Let $\theta\in\Qbar$ be a root of $x^3-x^2-7x+41/4$. Then $(\theta,-1/2)$ is a point of order $2$ on $E$. Let $L=K(\theta)$. We \gitlink{code/setup.m}{compute} that $L$ is a number field of degree $15$ with discriminant $-2^{10}\cdot 11^{13}$, that $4-\theta$ is not a square in $L$, and that $\alpha-\theta=\beta^2$ for some $\beta\in L$. For $n_0\in\{-2,\ldots,4\}$ put $\eta_{n_0}=1$ if $n_0$ is even and $\eta_{n_0}=4-\theta$ if $n_0$ is odd. We compute that
$$x(n_0G-3s)-\theta=\eta_{n_0}\rho_{n_0}^2$$
for some $\rho_{n_0}\in L$, and we put
$$a=\delta_{n_0}/\beta^2\in L, \quad b=a^5, \quad C_{n_0}\colon \eta_{n_0}Y^2=X^{11}+b^2.$$
The curve $C_{n_0}$ is a hyperelliptic curve of genus $5$ over $L$. We suppress the dependence of $a$ and $b$ on $n_0$ from the notation.

Let $F=L(\zeta_{11})$ and $B=F(\sqrt{4-\theta})$. We compute that $F$ is a number field of degree $30$ with discriminant $-2^{20}\cdot 11^{27}$, that it has a unique prime above $2$ and $3$ primes above $11$, whose completions are all isomorphic to $\Q_{11}(\zeta_{11})$, and that the ideal generated by $a$ in $F$ is the square of the prime above $2$. In particular, $a$ and $b$ are units at all the primes of $F$ not above $2$. The field $B$ is a number field of degree $60$ with discriminant $2^{60}\cdot 11^{56}$, and it has a unique prime above $2$ and $3$ primes above $11$. At $2$ of the $3$ primes $v$ of $F$ above $11$ we have $v(4-\theta)=5$, and $B/F$ is ramified, and at the third one $v(4-\theta)=10$, and $B/F$ is unramified. As $B$ has only $3$ primes above $11$, it follows that $4-\theta$ is not a square in $F_v$ for any prime $v$ of $F$ above $11$.

Let $k$ be a field of characteristic $0$ containing $\zeta_{11}$ and let $b\in k^\times$. We denote by $C$ the curve $Y^2=X^{11}+b^2$ over $k$, by $J$ its Jacobian, by $\sigma$ the automorphism $(X,Y)\mapsto(\zeta_{11}X,Y)$ of $C$, and we put $\lambda=1-\sigma$. As $C/\langle\sigma\rangle\simeq\PP^1$, we have $1+\sigma+\cdots+\sigma^{10}=0$ on $J$, so $\Z[\sigma]\simeq \Z[\zeta_{11}]$ acts on $J$, and $\lambda$ is an isogeny of degree $11$. The point $T=[(0,b)-\infty]\in J(k)$ is fixed by $\sigma$ and is non-zero, so $J[\lambda]=\langle T\rangle$. For a non-square $\eta\in k^\times$ we denote by $J^\eta$ the Jacobian of the quadratic twist $\eta Y^2=X^{11}+b^2$ of $C$, by $\tau$ the non-trivial automorphism of $k(\sqrt\eta)/k$, and we identify $J^\eta(k)$ with $\{D\in J(k(\sqrt\eta)): \tau(D)=-D\}$. The isogeny $\lambda$ commutes with $\tau$ and induces an isogeny of $J^\eta$, which we also denote by $\lambda$. For a field $k\supseteq F$ we always take $b$ to be the element $a^5$ defined above, and $\eta=4-\theta$. Then $C=C_{n_0}$ if $n_0$ is even, and $J^\eta$ is the Jacobian of $C_{n_0}$ if $n_0$ is odd. For $k=F$ the automorphism $\tau$ is the non-trivial automorphism of $B/F$.

\begin{proposition}\label{prop:genus5}
Let $\xi\in \Xns{121}(\Q)$, $\varphi(\xi)=nG$, and let $n_0$ and $w$ be as in \Cref{cor:descent}. Then there exists $\rho\in L^\times$ such that
$$P=\left(aw,\frac{a^5\rho}{\beta}\right)\in C_{n_0}(L),$$
and $X(P)=a$ if and only if $n=n_0$. The point
$$P_0=\left(a,\frac{a^5\rho_{n_0}}{\beta}\right)$$
lies on $C_{n_0}$. If $n_0$ is even, then $[P-P_0]\in J(F)$. If $n_0$ is odd, then the images of $P$ and $P_0$ under the isomorphism $C_{n_0}\rightarrow C$, $(X,Y)\mapsto(X,\sqrt\eta\, Y)$, over $B$, which we again denote by $P$ and $P_0$, satisfy $[P-P_0]\in J^\eta(F)$.
\end{proposition}

\begin{proof}
The function $x-\theta$ has divisor $2(\theta,-1/2)-2(O)$ and leading coefficient $1$, so by \Cref{lem:hom}, $Q\mapsto x(Q)-\theta$ induces a homomorphism $E(L)\rightarrow L^\times/L^{\times 2}$. Since $n\equiv n_0\pmod 2$, the points $nG-3s$ and $n_0G-3s$ differ by an element of $2E(L)$, so $x(nG-3s)-\theta=\eta_{n_0}\rho^2$ for some $\rho\in L^\times$. Combining this with \eqref{eq:descent} we get
$$\eta_{n_0}\rho^2=\beta^2+\delta_{n_0}w^{11}=\beta^2(1+aw^{11}),$$
and multiplying by $a^{10}/\beta^2$ we obtain that $P\in C_{n_0}(L)$. The claim about $P_0$ is the case $n=n_0$, and $X(P)=a$ if and only if $w=1$, so the second statement follows from \Cref{cor:descent}. If $n_0$ is even, then $C_{n_0}=C$ and $[P-P_0]\in J(L)\subseteq J(F)$. If $n_0$ is odd, then $\tau(P)$ and $\tau(P_0)$ are the images of $P$ and $P_0$ under the hyperelliptic involution, so $\tau([P-P_0])=-[P-P_0]$.
\end{proof}

\begin{lemma}\label{lem:kummer}
Let $k$ be a field of characteristic $0$ containing $\zeta_{11}$, let $b\in k^\times$, let $J$ be the Jacobian of $C\colon Y^2=X^{11}+b^2$ over $k$, let $\lambda=1-\sigma$, where $\sigma(X,Y)=(\zeta_{11}X,Y)$, and let $T=[(0,b)-\infty]$.
\begin{itemize}
\item[a)] The map
$$\mu_k\colon J(k)/\lambda J(k)\rightarrow k^\times/k^{\times 11},\quad \Big[\sum_i n_iP_i\Big]\mapsto \prod_i (Y(P_i)-b)^{n_i},$$
where $\sum_i n_iP_i$ runs through the divisors of degree $0$ whose support does not contain $(0,b)$, and where $Y-b$ takes the value $1$ at $\infty$, is a well-defined injective homomorphism, and $\mu_k(T)$ is the class of $1/(2b)$.
\item[b)] Let $\eta\in k^\times$ be a non-square, let $J^\eta$ be the Jacobian of $\eta Y^2=X^{11}+b^2$, let $\tau$ be the non-trivial automorphism of $k(\sqrt\eta)/k$, and identify $J^\eta(k)$ with $\{D\in J(k(\sqrt\eta)):\tau(D)=-D\}$. Then $J^\eta[\lambda](k)=0$, and $\mu_{k(\sqrt\eta)}$ induces an injective homomorphism
$$\mu_k\colon J^\eta(k)/\lambda J^\eta(k)\rightarrow \left(k(\sqrt\eta)^\times/k(\sqrt\eta)^{\times 11}\right)^-,$$
where the superscript $-$ denotes the subspace on which $\tau$ acts as $-1$.
\end{itemize}
\end{lemma}

\begin{proof}
The curve $C$ is the cyclic cover $X^{11}=(Y-b)(Y+b)$ of the $Y$-line, and the function $Y-b$ has divisor $11((0,b))-11(\infty)$ and leading coefficient $1$ with respect to the parameter $X^5/Y$ at $\infty$. Hence the first statement of a) is \cite[Theorem 2.3 and Section 3]{Schaefer98} (with the roles of $X$ and $Y$ interchanged, and with the polynomial $Y^2-b^2$ of degree $2$, which is prime to $11$). Since $T=-[(0,-b)-\infty]$ and $-1$ is an $11$-th power, $\mu_k(T)$ is the class of $1/(2b)$.

For b), note that $\tau(T)=T$, so if $hT\in J^\eta(k)$ for some $h\in\Z$, then $hT=-hT$, and hence $hT=0$. The map $\mu_{k(\sqrt\eta)}$ commutes with $\tau$, as $b\in k$, so it maps $J^\eta(k)$ to the subspace on which $\tau$ acts as $-1$. If $D\in J^\eta(k)$ and $\mu_{k(\sqrt\eta)}(D)=0$, then $D=\lambda D'$ with $D'\in J(k(\sqrt\eta))$ by a), so $2D=\lambda(D'-\tau(D'))$ with $D'-\tau(D')\in J^\eta(k)$. Since $11$ is divisible by $\lambda$ in $\Z[\sigma]$, we have $11D\in \lambda J^\eta(k)$, and it follows that $D=6\cdot 2D-11D\in\lambda J^\eta(k)$.
\end{proof}

For a field $k\supseteq F$ we call the maps $\mu_k$ of \Cref{lem:kummer} (for our $b$ and $\eta=4-\theta$) the \textit{Kummer maps}. For a number field $k\supseteq F$ we denote by $\Sel^\lambda(J/k)\subseteq k^\times/k^{\times 11}$ the $\lambda$-Selmer group, which is the set of classes whose localizations lie in the images of the local Kummer maps at all places. It contains $\mu_k(J(k)/\lambda J(k))$. The curve $C$ has good reduction at all the primes not above $2$ and $11$, since $b$ is a unit at these primes, so $\Sel^\lambda(J/k)\subseteq k(S_k,11)$, where $S_k$ is the set of primes of $k$ above $2$ and $11$. For odd $n_0$ we define $\Sel^\lambda(J^\eta/F)$ in the same way, and it is contained in $B(S_B,11)^-$.

\begin{remark}\label{rem:ranks}
Our arguments do not use the ranks of $J(F)$ and $J^\eta(F)$, but we can determine some of them. For odd $n_0$ the Selmer group $\Sel^\lambda(J^\eta/F)$ has dimension $1$ and contains the non-zero class $\mu_F([P_0-\infty])$ (\Cref{prop:odd_selmer}). As $J^\eta(F)$ is a $\Z[\zeta_{11}]$-module with no $\lambda$-torsion, it follows that it has rank $1$ over $\Z[\zeta_{11}]$ and rank $10$ over $\Z$. The non-trivial automorphism of $F/L$ acts on the $1$-dimensional $\Q(\zeta_{11})$-vector space $J^\eta(F)\otimes\Q$ semilinearly with respect to $\zeta_{11}\mapsto\zeta_{11}^{-1}$, so its fixed space $J^\eta(L)\otimes\Q$ has dimension $5$ over $\Q$, and the Jacobian of $C_{n_0}$ has rank $5$ over $L$. For even $n_0$ we get that the rank of $J(F)$ is at most $40$, $40$, $30$ and $30$ for $n_0=-2,0,2,4$ (\Cref{prop:even_selmer}).
\end{remark}

\section{Formal groups}\label{sec:formal}

Let $l$ be a finite extension of $\Q_{11}$ containing $\zeta_{11}$ and with residue field $\F_{11}$, and let $b\in\OO_l^\times$. For such a pair $(l,b)$ we use the following notation, with $C$, $J$, $\sigma$ and $\lambda$ as in \Cref{sec:genus5}. Let $\varpi$ be a uniformizer of $l$ and $e=v(\pi)$, so $v(11)=10e$. Let $\mathcal C$ be the closure of $C$ in the weighted projective plane $\PP(1,6,1)$ over $\OO_l$. This is a proper flat model of $C$ over $\OO_l$. Its special fiber is the curve $Y^2=(X+\overline b^2)^{11}$, which is geometrically integral and has a unique singular point $(-\overline b^2,0)$, and the point $\infty$ is a smooth point of both fibers. The differentials
$$\omega_j=\frac{X^{j-1}dX}{2Y},\quad j=1,\ldots,5,$$
form a basis of $H^0(\mathcal C,\omega_{\mathcal C/\OO_l})$, and $\sigma^*\omega_j=\zeta_{11}^j\omega_j$.

The identity component of the relative Picard functor of $\mathcal C$ over $\OO_l$ is represented by a smooth separated group scheme, whose generic fiber is $J$ (see \cite[9.3/1]{BLR90}, which applies as $\mathcal C$ is projective and flat over $\OO_l$ with geometrically reduced and irreducible fibers). Let $\Jhat$ be its formal group, which is a formal group of dimension $5$ over $\OO_l$ whose invariant differentials correspond to the $\omega_j$. Its points $\Jhat(\varpi\OO_l)$ form an open subgroup of finite index of $J(l)$. The automorphism $\sigma$ of $\mathcal C$ acts on $\Jhat$, and since $\sigma$ is the identity on $\mathcal C$ modulo $\pi$, its action on $\Jhat$ is the identity modulo $\pi$.

\begin{lemma}\label{lem:log}
Let $l$ be a finite extension of $\Q_{11}$ containing $\zeta_{11}$ and with residue field $\F_{11}$, and let $b\in\OO_l^\times$.
\begin{itemize}
\item[a)] The formal logarithm $\log=(\log_1,\ldots,\log_5)$ of $\Jhat$, normalized by $d\log_j=\omega_j$, has coefficients in $\OO_l$ (with respect to suitable formal coordinates over $\OO_l$), and
$$\log\colon \Jhat(\varpi\OO_l)\rightarrow (\varpi\OO_l)^5$$
is an isomorphism of groups.
\item[b)] For $m\geq 1$ put $H_m=\log^{-1}((\varpi^m\OO_l)^5)$. Then $\lambda$ acts on the logarithm by $\log_j\mapsto (1-\zeta_{11}^j)\log_j$, and $\lambda$ maps $H_m$ isomorphically onto $H_{m+e}$.
\item[c)] The logarithm extends uniquely to a homomorphism $\log\colon J(l)\rightarrow l^5$, whose kernel is the torsion subgroup of $J(l)$, which is finite. For points $P,Q$ in a disc of $C(l)$ on which the integrals of the $\omega_j$ converge, $\log[P-Q]=\int_Q^P(\omega_1,\ldots,\omega_5)$.
\end{itemize}
\end{lemma}

\begin{proof}
Choose formal coordinates $Z_1,\ldots,Z_5$ of $\Jhat$ over $\OO_l$ such that $dZ_j$ and $\omega_j$ agree at the origin. The power series of $[\sigma]$ is congruent to the identity modulo $\pi$, so all the coefficients of the power series of $[\lambda]=[1-\sigma]$ are divisible by $\pi$. Since $11/\pi^{10}$ is a unit of $\Z[\zeta_{11}]$, the endomorphism $[11]$ is the composition of $[\lambda]^{10}$ with an automorphism of $\Jhat$, and as the composition of power series without constant terms whose coefficients are divisible by $\pi^{i}$ and $\pi^{i'}$ has coefficients divisible by $\pi^{i+i'}$, all the coefficients of $[11]$ are divisible by $\pi^{10}$, and hence by $11$. Write $[11](Z)=11\,g(Z)$, where $g(Z)=Z+(\text{higher terms})$ has coefficients in $\OO_l$.

We prove that the coefficients $c_I$ of $\log$ (where $I$ is a multi-index) are integral by induction on the total degree $|I|$, the case $|I|=1$ being clear. Comparing the terms of total degree $M\geq 2$ in $\log(11g(Z))=11\log(Z)$, we get
$$(11-11^M)c_I=\sum_{|I'|<M}11^{|I'|}c_{I'}\cdot(\text{integral coefficients}),$$
and the right-hand side is divisible by $11$ by the induction hypothesis. As $(11-11^M)/11$ is a unit, $c_I$ is integral. Since $\log(Z)=Z+(\text{higher terms})$, its inverse $\exp$ also has integral coefficients, so $\log$ is an isomorphism of formal groups $\Jhat\rightarrow\widehat{\mathbb G}_a^5$ over $\OO_l$, and in particular $\log\colon \Jhat(\varpi\OO_l)\rightarrow (\varpi\OO_l)^5$ is an isomorphism. This proves a). As $\sigma^*\omega_j=\zeta_{11}^j\omega_j$, the endomorphism $\lambda$ acts on $\log_j$ by $1-\zeta_{11}^j$, which has valuation $e$, and b) follows.

As $\Jhat(\varpi\OO_l)$ has finite index in $J(l)$ and is torsion free by a), the logarithm extends uniquely to a homomorphism $J(l)\rightarrow l^5$, whose kernel is the torsion subgroup of $J(l)$, and this subgroup injects into $J(l)/\Jhat(\varpi\OO_l)$. For $P,Q$ in a disc on which the integrals converge, both sides of the last formula vanish for $P=Q$ and have the same derivative, which proves c).
\end{proof}

Note that by \Cref{lem:log}, $H_m/H_{m+1}\simeq\F_{11}^5$ via $D\mapsto \log(D)/\varpi^m \bmod \varpi$. We call the image of $D\in H_m\setminus H_{m+1}$ in $\F_{11}^5$ its \textit{leading vector}, and $m$ its \textit{depth}. Note also that $(1-\zeta_{11}^j)/\pi=1+\zeta_{11}+\cdots+\zeta_{11}^{j-1}\equiv j\pmod \pi$.

\begin{lemma}\label{lem:discs}
Let $l$ be a finite extension of $\Q_{11}$ containing $\zeta_{11}$ and with residue field $\F_{11}$, let $b\in\OO_l^\times$, let $f(X)=X^{11}+b^2$, and let $Q=(X_Q,Y_Q)\in C(l)$ with $X_Q,Y_Q\in \OO_l$.
\begin{itemize}
\item[a)] Suppose $Y_Q\in\OO_l^\times$. Let $P\in C(l)$ be such that $X_P\equiv X_Q$ and $Y_P\equiv Y_Q \pmod\varpi$, and put $t=X_P-X_Q$ and $d=v(t)$. Then $[P-Q]\in H_d$ and
$$\log[P-Q]\equiv t\left(\frac{X_Q^{j-1}}{2Y_Q}\right)_{j=1,\ldots,5}\pmod{\varpi^{2d}}.$$
\item[b)] Suppose $e=2$, $v(Y_Q)=1$ and $X_Q\equiv -\overline b^2\pmod\varpi$. Let $P=(X_Q+t,Y_P)\in C(l)$ with $d=v(t)\geq 28$ and $Y_P/Y_Q\equiv 1\pmod\varpi$. Then $[P-Q]\in H_{d-1}\setminus H_d$ and
$$\log[P-Q]\equiv \frac{t}{2Y_Q}\left(X_Q^{j-1}\right)_{j=1,\ldots,5}\pmod{\varpi^{d}}.$$
\end{itemize}
\end{lemma}

\begin{proof}
For a) note that $Q$ and $P$ are $\OO_l$-points of the smooth locus of $\mathcal C$ with the same reduction, so the class of the line bundle $\OO(P-Q)$ is trivial on the special fiber, and $[P-Q]\in\Jhat(\varpi\OO_l)$. The function $X-X_Q$ is a parameter of $\mathcal C$ at the reduction of $Q$, and the map $P\mapsto [P-Q]$ from the residue disc of $Q$ to $\Jhat$ is given by power series in $t$ with coefficients in $\OO_l$. Thus $\log[P-Q]=\sum_{h\geq 1}g_ht^h$ with $g_h\in\OO_l^5$, and $g_1=(X_Q^{j-1}/(2Y_Q))_j$ is the value of $(\omega_j/dX)_j$ at $Q$. This proves a).

For b), $Q$ reduces to the singular point of the special fiber, so we argue analytically. Put $\Delta(t)=(f(X_Q+t)-f(X_Q))/Y_Q^2$. Since $v(\binom{11}{h})=20$ for $1\leq h\leq 10$ and $v(Y_Q^2)=2$, the coefficient of $t^h$ in $\Delta$ has valuation at least $18$ for $h\leq 10$ and is $Y_Q^{-2}$ for $h=11$. For $v(t)\geq 1$ the series $Y(t)=Y_Q(1+\Delta(t))^{1/2}$ converges, and it gives the points of $C$ near $Q$ with $Y/Y_Q\equiv 1\pmod\varpi$. The binomial coefficients of $(1+\Delta)^{-1/2}$ are $11$-integral, so the coefficient of $t^h$ in $(X_Q+t)^{j-1}/(2Y(t))$ has valuation at least $-2h-1$. Integrating term by term, the term with $t^{h+1}$ in $I_j(t)=\int_0^t (X_Q+u)^{j-1}du/(2Y(u))$ has valuation at least
$$(h+1)d-2h-1-20v_{11}(h+1)>d-1 \quad\text{for } h\geq 1,$$
since $d\geq 28$ and $20v_{11}(h+1)\leq 2h$. Hence $I(t)=(I_1(t),\ldots,I_5(t))\in(\varpi^{d-1}\OO_l)^5$ and $I(t)\equiv (t/(2Y_Q))(X_Q^{j-1})_j\pmod{\varpi^d}$. By \Cref{lem:log} a), $\exp(I(t))\in H_{d-1}$. By \Cref{lem:log} c), $\log[P-Q]=I(t)=\log\exp(I(t))$, so the maps $t\mapsto [P-Q]$ and $t\mapsto \exp(I(t))$, which are rigid analytic on the disc $v(t)\geq 28$ and take the value $0$ at $t=0$, differ by a torsion point of $J(l)$. As the torsion of $J(l)$ is finite, the two maps are equal. The first coordinate of $I(t)$ has valuation $d-1$, so $[P-Q]\notin H_d$.
\end{proof}

\begin{lemma}\label{lem:kummer_formal}
Let $l$ be a finite extension of $\Q_{11}$ containing $\zeta_{11}$ and with residue field $\F_{11}$, and let $b\in\OO_l^\times$.
\begin{itemize}
\item[a)] Suppose $e=1$, so $l\simeq\Q_{11}(\zeta_{11})$, take $\varpi=\pi$, suppose that $\overline b^2=1$, and let $\mu_l$ be the map of \Cref{lem:kummer} a). Then $\mu_l(H_2)=0$, and for $D\in H_1$ with leading vector $(c_1,\ldots,c_5)$ we have
$$\mu_l(D)=-\frac{1}{2\overline b}\left(\sum_{j=1}^5 \ell_{j-1}c_j\right)\kappa_l,$$
where $\kappa_l$ is the class of $1+\pi^{11}$ in $l^\times/l^{\times 11}$ and
$$\ell_0+\ell_1X+\cdots+\ell_4X^4=\prod_{h\in\{2,3,4,8\}}\frac{X-h}{-h}=1+2X+2X^2+X^3+9X^4\in\F_{11}[X].$$
\item[b)] Suppose that $l=k(\sqrt\eta)$, where $k\simeq\Q_{11}(\zeta_{11})$, $\eta,b\in k$ and $v_k(\eta)$ is odd, so $e=2$. Let $\tau$ be the non-trivial automorphism of $l/k$, let $J^\eta$ be the Jacobian of $\eta Y^2=X^{11}+b^2$, with $J^\eta(k)$ identified with $\{D\in J(l):\tau(D)=-D\}$, and let $\mu_k$ be the map of \Cref{lem:kummer} b) for $J^\eta$ over $k$. Choose $\varpi$ with $\tau(\varpi)=-\varpi$, and put $H_m^-=\{D\in H_m:\tau(D)=-D\}$. Then $H_2^-=H_3^-=\lambda H_1^-$, $\mu_k(H_2^-)=0$, and the restriction of $\mu_k$ to $H_1^-$ factors through the isomorphism $H_1^-/H_2^-\simeq\F_{11}^5$ given by the leading vector.
\end{itemize}
\end{lemma}

\begin{proof}
a) By \Cref{lem:log} b), $H_2=\lambda H_1\subseteq\lambda J(l)$, so $\mu_l(H_2)=0$. Let $Q_0=(0,-b)$ and $Q_i=(X_i,Y_i)$ for $(X_1,\ldots,X_4)=(2,3,4,8)$, where $Y_i\in\OO_l$ is a square root of $X_i^{11}+b^2$, which exists as $X_i+1$ is a square modulo $11$. For $t=(t_0,\ldots,t_4)\in(\pi\OO_l)^5$ let $Q_i(t_i)$ be the point of $C(l)$ with $X$-coordinate $X(Q_i)+t_i$ in the residue disc of $Q_i$. By \Cref{lem:discs} a), the map $t\mapsto \log\sum_i[Q_i(t_i)-Q_i]$ is given by integral power series whose linear part is $t\mapsto \sum_i t_i(X(Q_i)^{j-1}/(2Y(Q_i)))_j$, which is invertible modulo $\pi$ (as the $X(Q_i)$ are distinct modulo $\pi$). Hence $t\mapsto\sum_i[Q_i(t_i)-Q_i]$ is a bijection $(\pi\OO_l)^5\rightarrow H_1$, and the leading vector $c$ of $\sum_i[Q_i(t_i)-Q_i]$ satisfies $\sum_i \overline u_i(X(Q_i)^{j-1}/(2Y(Q_i)))_j=c$, where $t_i=\pi u_i$. Using Lagrange interpolation we get $\overline u_0=2\overline Y(Q_0)\sum_j\ell_{j-1}c_j=-2\overline b\sum_j\ell_{j-1}c_j$.

We have $\mu_l(\sum_i[Q_i(t_i)-Q_i])=\prod_i (Y(Q_i(t_i))-b)/(Y(Q_i)-b)$. For $i\geq 1$,
$$f(X_i+\pi u_i)-f(X_i)\equiv \pi^{11}\left(\frac{11}{\pi^{10}}X_i^{10}u_i+u_i^{11}\right)\equiv \pi^{11}(-\overline u_i+\overline u_i)\equiv 0\pmod{\pi^{12}},$$
where $f(X)=X^{11}+b^2$, as $11/\pi^{10}\equiv -1\pmod\pi$ and $v(\binom{11}{h}\pi^h)\geq 12$ for $2\leq h\leq 10$. Since $Y(Q_i)$ and $Y(Q_i)-b$ are units, it follows that $(Y(Q_i(t_i))-b)/(Y(Q_i)-b)\equiv 1\pmod{\pi^{12}}$. For $i=0$ we have $Y(Q_0(t_0))=-b(1+t_0^{11}/b^2)^{1/2}$, so
$$\frac{Y(Q_0(t_0))-b}{-2b}\equiv 1+\frac{\pi^{11}u_0^{11}}{4b^2}\equiv 1+\pi^{11}\frac{\overline u_0}{4\overline b^2}\pmod{\pi^{12}}.$$
Finally, $1+\pi^{12}\OO_l\subseteq l^{\times 11}$ (using $\log$ and $\exp$ on $1+\pi^2\OO_l$), and the class of $1+\pi^{11}y$ is $\overline y\kappa_l$ for $y\in\OO_l$. Putting these together proves a).

b) Since the model $\mathcal C$ and the differentials $\omega_j$ are defined over $\OO_k$, the logarithm commutes with $\tau$. If $\log D=\varpi^my$, then $\log\tau(D)=(-1)^m\varpi^m\tau(y)\equiv (-1)^m\varpi^my\pmod{\varpi^{m+1}}$, as $\tau$ acts trivially on the residue field. Thus $\tau$ acts as $(-1)^m$ on $H_m/H_{m+1}$. If $D\in H_2^-$, then the image of $D$ in $H_2/H_3$ equals its negative, so $D\in H_3$. By \Cref{lem:log} b), $\lambda$ maps $H_1$ isomorphically onto $H_3$, and it commutes with $\tau$, so $H_3^-=\lambda H_1^-$, and $\mu_k(H_3^-)=0$. Finally, the map $H_1^-\rightarrow H_1/H_2$ is surjective, since for $D\in H_1$ the element $6(D-\tau(D))\in H_1^-$ has the same image in $H_1/H_2$ as $12D$, which is the image of $D$. Its kernel is $H_2^-$.
\end{proof}

\section{Selmer groups}\label{sec:selmer}

\begin{lemma}\label{lem:class_groups}
Let $S_F$ and $S_B$ be the sets of primes of $F$ and of $B$ above $2$ and $11$.
\begin{itemize}
\item[a)] The $11$-parts of the class groups of $F$ and $B$ are trivial.
\item[b)] We have $\dim F(S_F,11)=19$, $\dim B(S_B,11)=34$ and $\dim B(S_B,11)^-=15$, where the superscript $-$ denotes the subspace on which the non-trivial automorphism $\tau$ of $B/F$ acts as $-1$.
\end{itemize}
\end{lemma}

\begin{proof}
The root discriminants of $F$ and $B$ are $(2^{20}\cdot 11^{27})^{1/30}<19$ and $(2^{60}\cdot 11^{56})^{1/60}<19$. Suppose $M$ is an unramified cyclic extension of degree $11$ of $F$ or of $B$. Then $M$ is a totally complex field of degree $N\geq 330$ with the same root discriminant, which is less than $19$. On the other hand, the unconditional bound of Odlyzko \cite[Table 4]{Odlyzko76}, with the parameter $b=9$, gives $|d_M|>20.710^{N}e^{-24.001}$ (the constants in the table are rounded in the safe direction, see the description of the tables in \cite{Odlyzko76}), so the root discriminant of $M$ is larger than
$$20.710\, e^{-24.001/330}>20.710\left(1-\frac{24.001}{330}\right)>19,$$
which is a contradiction. We \gitlink{code/class_groups.m}{verify} the discriminants and the inequalities. This proves a).

The fields $F$ and $B$ are totally complex of degrees $30$ and $60$, they contain $\zeta_{11}$, and $S_F$ and $S_B$ both have $4$ elements (see \Cref{sec:genus5}). By a) we get $\dim F(S_F,11)=15+4=19$ and $\dim B(S_B,11)=30+4=34$. Since $[B:F]=2$, the subspace of $B(S_B,11)$ fixed by $\tau$ is the image of $F(S_F,11)$, so $\dim B(S_B,11)^-=15$.
\end{proof}

For a place $v$ of a number field $k$ and a class $c\in k^\times/k^{\times 11}$ we denote by $\loc_v(c)$ its image in $k_v^\times/k_v^{\times 11}$.

\begin{lemma}\label{lem:local_images}
Let $n_0\in\{-2,\ldots,4\}$ and let $v$ be a prime of $F$ above $11$. Then the image of the Kummer map $\mu_{F_v}$ of $J$ has dimension $6$. If $n_0$ is odd, then the image of the Kummer map $\mu_{F_v}$ of $J^\eta$, where $\eta=4-\theta$, has dimension $5$.
\end{lemma}

\begin{proof}
For an isogeny $\psi\colon V\rightarrow V$ of an abelian variety over a finite extension $k$ of $\Q_p$ we have
$$\#V(k)/\psi V(k)=\#V[\psi](k)\cdot |\det \psi'(0)|_k^{-1},$$
where $\psi'(0)$ is the action of $\psi$ on the tangent space at the origin and $|\cdot|_k$ is the normalized absolute value. This is \cite[Lemma 3.8]{Schaefer96} in the case of an isogeny from $V$ to itself, in which the orders of the groups of components that appear there cancel. We have $F_v\simeq\Q_{11}(\zeta_{11})$ (see \Cref{sec:genus5}), and the determinant of $\lambda$ on the tangent space of $J$ and of $J^\eta$ is $\prod_{j=1}^5(1-\zeta_{11}^j)$, which has valuation $5$ in $F_v$. As $J[\lambda](F_v)=\langle T\rangle$, and as $J^\eta[\lambda](F_v)=0$ by \Cref{lem:kummer} b) ($4-\theta$ is not a square in $F_v$), the lemma follows from the injectivity of the Kummer maps (\Cref{lem:kummer}).
\end{proof}

\begin{proposition}\label{prop:odd_selmer}
Let $n_0\in\{-1,1,3\}$ and $\eta=4-\theta$. For a prime $v$ of $F$ above $11$ let $\tilde v$ be the prime of $B$ above $v$, and let $W_v\subseteq (B_{\tilde v}^\times/B_{\tilde v}^{\times 11})^-$ be the image of the Kummer map of $J^\eta$ over $F_v$. Let
$$\mathcal S=\{c\in B(S_B,11)^- : \loc_{\tilde v}(c)\in W_v \text{ for all } v\mid 11\}.$$
\begin{itemize}
\item[a)] We have $\Sel^\lambda(J^\eta/F)\subseteq\mathcal S$, and $\mathcal S$ is $1$-dimensional, spanned by $\mu_F([P_0-\infty])$.
\item[b)] Let $v$ be one of the two primes of $F$ above $11$ with $v(4-\theta)$ odd, and let $\kappa_v^-\in W_v$ be the image under the Kummer map of an element of $H_1^-$ with leading vector $(1,4,9,6,3)$, where $H_1^-$ and the leading vectors are taken for the pair $(B_{\tilde v},b)$ and a uniformizer $\varpi$ of $B_{\tilde v}$ with $\tau(\varpi)=-\varpi$ (see \Cref{lem:kummer_formal} b)). Then $\kappa_v^-\neq 0$, $\loc_{\tilde v}(\mathcal S)$ is $1$-dimensional, and $\kappa_v^-\notin\loc_{\tilde v}(\mathcal S)$.
\end{itemize}
\end{proposition}

\begin{proof}
The inclusion in a) is clear from the definitions. We \gitlink{code/odd_selmer.m}{compute} the rest as follows. We find $15$ elements of $B(S_B,11)^-$ of the form $g/\tau(g)$, with $g$ an $S$-unit in one of the fields $L(\sqrt{4-\theta})$ and $L(\sqrt{-11(4-\theta)})$ of degree $30$ (computed under GRH), and we check that their valuations outside $S_B$ are divisible by $11$ and that their localizations at the $3$ primes above $11$ are linearly independent. By \Cref{lem:class_groups} b), they form a basis of $B(S_B,11)^-$, and this does not depend on GRH. At each of the $3$ primes $v$ above $11$ we compute the images of the classes $6[P-\tau(P)]$ for points $P\in C(B_{\tilde v})$ until they span a space of dimension $5$, which is then equal to $W_v$ by \Cref{lem:local_images}. Then we compute $\mathcal S$ and check that it contains the class $\mu_F([P_0-\infty])$, which is non-zero. For b) we construct an explicit element of $H_1^-$ with the given leading vector, as in the proof of \Cref{lem:kummer_formal} a). We take $6\sum_i[Q_i^+-Q_i^-]$, where $Q_i^{\pm}$ are the points of $C(B_{\tilde v})$ with $X$-coordinates $h_i\pm\varpi u_i$, for $h_i\in\{0,2,3,4,8\}$, such that $\tau(Q_i^+)=Q_i^-$, and where the $u_i$ are chosen such that the leading vector is $(1,4,9,6,3)$. We compute its image $\kappa_v^-$ under the Kummer map, and \gitlink{code/single_place.m}{check} that $\kappa_v^-\neq 0$ and $\kappa_v^-\notin \loc_{\tilde v}(\mathcal S)$.
\end{proof}

\begin{proposition}\label{prop:even_selmer}
Let $n_0\in\{-2,0,2,4\}$. For a prime $v$ of $F$ above $11$ let $W_v\subseteq F_v^\times/F_v^{\times 11}$ be the image of the Kummer map of $J$ over $F_v$, and let
$$\mathcal S=\{c\in F(S_F,11): \loc_v(c)\in W_v \text{ for all } v\mid 11\}.$$
\begin{itemize}
\item[a)] We have $\Sel^\lambda(J/F)\subseteq\mathcal S$, and $\dim\mathcal S=5,5,4,4$ for $n_0=-2,0,2,4$, respectively.
\item[b)] Let $v$ be one of the two primes of $F$ above $11$ with $v(4-\theta)$ odd, and let $\kappa_v$ be the class of $1+\pi^{11}$ in $F_v^\times/F_v^{\times 11}$. Then $\loc_v$ is injective on $\mathcal S$, and $\kappa_v\notin\loc_v(\mathcal S)$.
\end{itemize}
\end{proposition}

\begin{proof}
The inclusion in a) is clear from the definitions. We \gitlink{code/even_selmer.m}{compute} the rest. We find $19$ generators of $F(S_F,11)$ under GRH, and we check that their valuations outside $S_F$ are divisible by $11$ and that their localizations at the primes above $11$ are linearly independent, so they form a basis by \Cref{lem:class_groups} b). At each of the $3$ primes $v$ above $11$ we compute the images $Y(P)-b$ of the classes $[P-\infty]$ for points $P\in C(F_v)$, together with $\mu_{F_v}(T)$, until they span a space of dimension $6$, which is then equal to $W_v$ by \Cref{lem:local_images}. Then we compute $\mathcal S$, and \gitlink{code/single_place.m}{check} b).
\end{proof}

\begin{remark}
Imposing also the local conditions at the prime of $F$ above $2$ does not make the spaces $\mathcal S$ of \Cref{prop:even_selmer} smaller (see \githubbare{code/even_selmer.m}). In \Cref{prop:odd_selmer,prop:even_selmer} the statements b) hold for both primes $v$ with $v(4-\theta)$ odd, but not for the third prime above $11$ (for $n_0=2$, the localization at the third prime is not injective on $\mathcal S$).
\end{remark}

\begin{lemma}\label{lem:division}
Let $A$ be an abelian variety over a number field $k$, let $\psi$ be an isogeny from $A$ to itself defined over $k$, and let $v$ be a place of $k$. Suppose that the map $A(k)/\psi A(k)\rightarrow A(k_v)/\psi A(k_v)$ is injective and that $A[\psi](k_v)=A[\psi](k)$. If $D\in A(k)$ and $D'\in A(k_v)$ satisfy $\psi D'=D$, then $D'\in A(k)$.
\end{lemma}

\begin{proof}
The image of $D$ in $A(k_v)/\psi A(k_v)$ is $0$, so by the injectivity $D=\psi D_0$ for some $D_0\in A(k)$. Then $D_0-D'\in A[\psi](k_v)=A[\psi](k)$, so $D'=D_0-(D_0-D')\in A(k)$.
\end{proof}

\begin{lemma}\label{lem:division_hyp}
Let $v$ be one of the two primes of $F$ above $11$ with $v(4-\theta)$ odd.
\begin{itemize}
\item[a)] If $n_0\in\{-2,0,2,4\}$, then the Jacobian $J$ over $F$, the isogeny $\lambda$ and the place $v$ satisfy the hypotheses of \Cref{lem:division}.
\item[b)] If $n_0\in\{-1,1,3\}$, then the Jacobian $J^\eta$ over $F$, where $\eta=4-\theta$, the isogeny $\lambda$ and the place $v$ satisfy the hypotheses of \Cref{lem:division}.
\end{itemize}
\end{lemma}

\begin{proof}
a) Let $D\in J(F)$ be such that its image in $J(F_v)$ lies in $\lambda J(F_v)$. Then $\loc_v(\mu_F(D))=\mu_{F_v}(D)=0$. Since $\mu_F(D)\in\Sel^\lambda(J/F)\subseteq\mathcal S$, where $\mathcal S$ is as in \Cref{prop:even_selmer}, and $\loc_v$ is injective on $\mathcal S$ by \Cref{prop:even_selmer} b), we get $\mu_F(D)=0$, so $D\in\lambda J(F)$ by \Cref{lem:kummer} a). As $J[\lambda]=\langle T\rangle$ and $T\in J(F)$, we have $J[\lambda](F_v)=J[\lambda](F)$.

b) Let $D\in J^\eta(F)$ be such that its image in $J^\eta(F_v)$ lies in $\lambda J^\eta(F_v)$, and let $\tilde v$ be the prime of $B$ above $v$. Then $\loc_{\tilde v}(\mu_F(D))=\mu_{F_v}(D)=0$. Since $\mu_F(D)\in\Sel^\lambda(J^\eta/F)\subseteq\mathcal S$, where $\mathcal S$ is as in \Cref{prop:odd_selmer}, and $\mathcal S$ and $\loc_{\tilde v}(\mathcal S)$ are both $1$-dimensional by \Cref{prop:odd_selmer}, we get $\mu_F(D)=0$, so $D\in\lambda J^\eta(F)$ by \Cref{lem:kummer} b). As $4-\theta$ is not a square in $F_v$, \Cref{lem:kummer} b) gives $J^\eta[\lambda](F_v)=J^\eta[\lambda](F)=0$.
\end{proof}

\section{The odd classes}\label{sec:odd}

Let $v_\fp$ be the valuation of $K$ at the prime $\fp$ above $11$. Then $v_\fp(2-z)=1$ and $v_\fp(11)=5$.

\begin{lemma}\label{lem:depth}
Let $n_0\in\{-2,\ldots,4\}$, let $n\equiv n_0\pmod{4356}$ with $n\neq n_0$, and let $w\in K^\times$ be such that $x(nG-3s)=\alpha+\delta_{n_0}w^{11}$. Put $\nu=v_{11}(n-n_0)\geq 2$. Then
$$v_\fp(w-1)=\begin{cases}5\nu-3 & \text{if } n_0 \text{ is odd},\\ 5\nu-4 & \text{if } n_0 \text{ is even}.\end{cases}$$
\end{lemma}

\begin{proof}
Over the completion $K_\fp$, put $x'=(x-4)/(2-z)^2$ and $y'=(y+1/2)/(2-z)^3$. Then
$$y'^2=x'^3+\frac{11}{(2-z)^2}x'^2+\frac{33}{(2-z)^4}x'+\frac{121}{4(2-z)^6}$$
is a Weierstrass model of $E$ with integral coefficients. Let $t'=-x'/y'$. We have $t'(2G)=4(2-z)$ (see \githubbare{code/even_geometry.m}), so $2G$ lies in the kernel of reduction of this model. As $1>v_\fp(11)/10$, the formal logarithm is an isomorphism preserving valuations on the points with $v_\fp(t')\geq 1$ (see \cite[Section IV.6]{Silverman}), and since $n-n_0=4m$ with $v_{11}(m)=\nu$, we get $v_\fp(t'((n-n_0)G))=v_\fp(t'(2G))+v_\fp(2m)=1+5\nu$.

Let $q_0=n_0G-3s$. Writing the addition law in the formal parameter, $x'(q_0+Q)$ is a power series in $t'(Q)$ with coefficients in $\Z[x'(q_0),y'(q_0),11/(2-z)^2,33/(2-z)^4,121/(4(2-z)^6)]$ whose linear term is $2y'(q_0)t'(Q)$. We \gitlink{code/odd_geometry.m}{compute} that $v_\fp(x'(q_0))=v_\fp(y'(q_0))=1$ and $v_\fp(\delta_{n_0})=2$ if $n_0$ is odd, and we \gitlink{code/even_geometry.m}{compute} that $v_\fp(x'(q_0))=v_\fp(y'(q_0))=0$ and $v_\fp(\delta_{n_0})=2$ if $n_0$ is even. Hence for $Q=(n-n_0)G$,
$$v_\fp\big(x(nG-3s)-x(q_0)\big)=2+v_\fp\big(x'(q_0+Q)-x'(q_0)\big)=\begin{cases}5\nu+4 & \text{if } n_0 \text{ is odd},\\ 5\nu+3 & \text{if } n_0 \text{ is even},\end{cases}$$
as the higher terms have valuation at least $2(1+5\nu)$. By assumption, $x(nG-3s)-x(q_0)=\delta_{n_0}(w^{11}-1)$, so $v_\fp(w^{11}-1)$ equals $5\nu+2$ or $5\nu+1$. In particular $w\equiv 1\pmod\fp$, and if $v_\fp(w-1)=h$, then in the expansion of $w^{11}-1$ in powers of $w-1$ the term $11(w-1)$, of valuation $5+h$, has smaller valuation than all the others, so $v_\fp(w^{11}-1)=5+h$. The lemma follows.
\end{proof}

\begin{lemma}\label{lem:odd_end}
Let $n_0\in\{-1,1,3\}$ and $\eta=4-\theta$, let $v$ be one of the two primes of $F$ above $11$ with $v(4-\theta)$ odd, let $k=F_v$, and let $l=B_{\tilde v}$ be the completion of $B$ at the prime $\tilde v$ above $v$. Let $H_1$ and the leading vectors be taken for the pair $(l,b)$ and a uniformizer $\varpi$ of $l$ with $\tau(\varpi)=-\varpi$, and let $H_1^-=\{D\in H_1:\tau(D)=-D\}$. Then there is no $D\in J^\eta(F)$ whose image in $J^\eta(k)$ lies in $H_1^-$ and has leading vector a non-zero multiple of $(1,4,9,6,3)$.
\end{lemma}

\begin{proof}
Suppose the opposite, and let $D$ be such a point. Changing the uniformizer $\varpi$ to another one with the same property multiplies $\varpi$ by an element of $\OO_k^\times$, and hence the leading vectors of the elements of $H_1^-$ by a non-zero scalar, so we may assume that $\varpi$ is the uniformizer used in \Cref{prop:odd_selmer} b). By \Cref{lem:kummer_formal} b), $\mu_k(D)$ is a non-zero multiple of $\kappa_v^-$. On the other hand, $\mu_k(D)=\loc_{\tilde v}(\mu_F(D))\in\loc_{\tilde v}(\mathcal S)$, as $\mu_F(D)\in\Sel^\lambda(J^\eta/F)\subseteq\mathcal S$. This contradicts \Cref{prop:odd_selmer} b).
\end{proof}

\begin{proposition}\label{prop:odd}
Let $n_0\in\{-1,1,3\}$, let $\xi\in\Xns{121}(\Q)$, and suppose $\varphi(\xi)=nG$ with $n\equiv n_0\pmod{4356}$. Then $n=n_0$.
\end{proposition}

\begin{proof}
Suppose the opposite, that $n\neq n_0$, and let $\nu=v_{11}(n-n_0)$. Let $v$ be one of the two primes of $F$ above $11$ with $v(4-\theta)$ odd, let $k=F_v$, and let $l=B_{\tilde v}$ be the completion of $B$ at the prime $\tilde v$ above $v$. Then $l=k(\sqrt\eta)$ is a ramified quadratic extension of $k\simeq\Q_{11}(\zeta_{11})$, so $e=2$ for the pair $(l,b)$, and $\varpi=\sqrt\eta/\pi^2$ is a uniformizer of $l$ with $\tau(\varpi)=-\varpi$.

Let $P$ and $P_0$ be the points of $C(B)$ from \Cref{prop:genus5}, and put $D=[P-P_0]\in J^\eta(F)$. We \gitlink{code/odd_singular_reduction.m}{compute} that $a\equiv -1\pmod v$ (so $\overline b^2=\overline a^{10}=1$ and $X(P_0)\equiv-\overline b^2$) and that $v_l(Y(P_0))=1$. Replacing $\rho$ by $-\rho$ in \Cref{prop:genus5} if necessary, which replaces $P$ by its image under the hyperelliptic involution, we may assume that $Y(P)/Y(P_0)\equiv 1\pmod\varpi$, as $Y(P)^2-Y(P_0)^2=f(X(P))-f(a)$, where $f(X)=X^{11}+b^2$, has valuation larger than $2$. By \Cref{cor:descent} and \Cref{lem:depth},
$$d:=v_l(X(P)-a)=v_l(a(w-1))=4(5\nu-3)=20\nu-12\geq 28,$$
so by \Cref{lem:discs} b), the image of $D$ in $J^\eta(k)$ lies in $H_{d-1}^-$ and $\log D\equiv (t/(2Y(P_0)))(a^{j-1})_j\pmod{\varpi^d}$, where $t=X(P)-a$.

Let $N=10\nu-7$, so $d-1-2N=1$. By \Cref{lem:log} b), with $e=2$, for $0\leq i\leq N$ there is a unique $D_i'\in H_{d-1-2i}$ with $\lambda^iD_i'=D$, and $\lambda D_{i+1}'=D_i'$. The logarithm commutes with $\tau$, as $\mathcal C$ and the $\omega_j$ are defined over $\OO_k$, so $\tau(D_i')\in H_{d-1-2i}$, and as $\lambda^i\tau(D_i')=\tau(D)=-D$, the uniqueness gives $\tau(D_i')=-D_i'$. Hence $D_i'\in J^\eta(k)$. By \Cref{lem:division,lem:division_hyp} b), applied $N$ times, $D_N'$ is the image of a point of $J^\eta(F)$, and it lies in $H_1^-$. By \Cref{lem:log} b),
$$\log_j D_N'=(1-\zeta_{11}^j)^{-N}\log_j D\equiv \frac{t}{2Y(P_0)\pi^N}\,j^{-N}(-1)^{j-1}\pmod{\varpi^2},$$
using $(1-\zeta_{11}^j)/\pi\equiv j\pmod \pi$, $a\equiv -1\pmod\varpi$ and $v_l(t/(2Y(P_0)\pi^N))=d-1-2N=1$. As $N\equiv 3\pmod{10}$, the leading vector of $D_N'$ is a non-zero multiple of
$$\left((-1)^{j-1}j^{-3}\right)_{j=1,\ldots,5}=(1,4,9,6,3)\in\F_{11}^5,$$
which contradicts \Cref{lem:odd_end}.
\end{proof}

\section{The even classes}\label{sec:even}

\begin{lemma}\label{lem:even_end}
Let $n_0\in\{-2,0,2,4\}$, let $v$ be one of the two primes of $F$ above $11$ with $v(4-\theta)$ odd, and let $l=F_v$, with $H_m$ and the leading vectors taken for the pair $(l,b)$ and $\varpi=\pi$. Let $D\in J(F)$ be such that its image in $J(l)$ lies in $H_1\setminus H_2$ and has leading vector $(c_1,\ldots,c_5)$. Then $\sum_{j=1}^5\ell_{j-1}c_j=0$, where $\ell_0,\ldots,\ell_4$ are as in \Cref{lem:kummer_formal} a).
\end{lemma}

\begin{proof}
As $b=a^5$, where $a$ is a unit at $v$, and the residue field of $l$ is $\F_{11}$, we have $\overline b^2=\overline a^{10}=1$. By \Cref{lem:kummer_formal} a), $\mu_l(D)=-(2\overline b)^{-1}(\sum_j\ell_{j-1}c_j)\kappa_v$. On the other hand, $\mu_l(D)=\loc_v(\mu_F(D))\in\loc_v(\mathcal S)$, where $\mathcal S$ is as in \Cref{prop:even_selmer}, as $\mu_F(D)\in\Sel^\lambda(J/F)\subseteq\mathcal S$. Since $\kappa_v\notin\loc_v(\mathcal S)$ by \Cref{prop:even_selmer} b), and in particular $\kappa_v\neq 0$, it follows that $\sum_j\ell_{j-1}c_j=0$.
\end{proof}

\begin{proposition}\label{prop:even}
Let $n_0\in\{-2,0,2,4\}$, let $\xi\in\Xns{121}(\Q)$, and suppose $\varphi(\xi)=nG$ with $n\equiv n_0\pmod{4356}$. Then $n=n_0$.
\end{proposition}

\begin{proof}
Suppose the opposite, that $n\neq n_0$, and let $\nu=v_{11}(n-n_0)$. Let $v$ be one of the two primes of $F$ above $11$ with $v(4-\theta)$ odd and let $l=F_v\simeq\Q_{11}(\zeta_{11})$, so $e=1$ for the pair $(l,b)$ and we can take $\varpi=\pi$. Let $P,P_0\in C(F)$ be as in \Cref{prop:genus5} and $D=[P-P_0]\in J(F)$. We \gitlink{code/even_geometry.m}{compute} that $a\equiv 8\pmod v$ and that $Y(P_0)$ is a unit at $v$. As $Y(P)^2-Y(P_0)^2=f(X(P))-f(a)$, where $f(X)=X^{11}+b^2$, has positive valuation, replacing $\rho$ by $-\rho$ in \Cref{prop:genus5} if necessary, we may assume that $Y(P)\equiv Y(P_0)\pmod\pi$. By \Cref{cor:descent} and \Cref{lem:depth},
$$d:=v(X(P)-a)=2(5\nu-4)=10\nu-8\geq 12,$$
so by \Cref{lem:discs} a), $D\in H_d$ and $\log D\equiv (t/(2Y(P_0)))(a^{j-1})_j\pmod{\pi^{2d}}$, where $t=X(P)-a$.

By \Cref{lem:log} b), with $e=1$, for $0\leq i\leq d-1$ there is a unique $D_i'\in H_{d-i}$ with $\lambda^iD_i'=D$, and $\lambda D_{i+1}'=D_i'$. By \Cref{lem:division,lem:division_hyp} a), applied $d-1$ times, $D_{d-1}'$ is the image of a point of $J(F)$, and it lies in $H_1$. By \Cref{lem:log} b),
$$\log_jD_{d-1}'=(1-\zeta_{11}^j)^{-(d-1)}\log_jD\equiv \frac{t}{2Y(P_0)\pi^{d-1}}\,j^{-(d-1)}8^{j-1}\pmod{\pi^2},$$
and $v(t/(2Y(P_0)\pi^{d-1}))=1$. As $d-1=10\nu-9\equiv 1\pmod{10}$, the image $D_{d-1}'$ lies in $H_1\setminus H_2$, and its leading vector is a non-zero multiple of $(8^{j-1}/j)_{j}$. Since
$$\sum_{j=1}^5\ell_{j-1}\frac{8^{j-1}}{j}=1+8+6+7+5=5\neq 0 \quad\text{in } \F_{11},$$
this contradicts \Cref{lem:even_end}.
\end{proof}

\section{Proof of \texorpdfstring{\Cref{thm:main}}{Theorem 1.1}}\label{sec:proof}

Let $\xi\in\Xns{121}(\Q)$. By \Cref{cor:integral} $\xi$ is not a cusp, and $\varphi(\xi)=nG$ for some $n\in\Z$. By \Cref{prop:sieve} there is an $n_0\in\{-2,\ldots,4\}$ with $n\equiv n_0\pmod{4356}$, and by \Cref{prop:odd,prop:even} we have $n=n_0$. By \Cref{lem:cm_lifts}, $\xi$ is the unique rational point above $n_0G$, which is a CM point with the discriminant $D$ given in \Cref{tab:cm}. Conversely, by \Cref{lem:cm_lifts} these $7$ CM points are rational, which proves the theorem.

\section{Computations}\label{sec:computations}

All the computations were done in Magma V2.30-1 \cite{magma}, on the \textit{Mordell} server at the Department of Mathematics, University of Zagreb, which has an AMD EPYC 9175F processor with 16 cores (32 threads) and 384 GB of RAM. All of them can be rerun with the script \githubbare{run_all.sh}, which also checks that every computation reaches its success marker, in about $4$ minutes of wall time and $10$ minutes of CPU time (with at most $3$ Magma processes at a time). The longest computations are the Selmer groups for the odd classes ($2$ minutes for all $3$ classes at the $11$-adic precision of $160$ digits) and the supplementary checks below ($2$ minutes).

The local computations at the primes above $11$ were done with $p$-adic precision $160$, and the Selmer groups for the odd classes also with precision $80$, with the same results. We use the image of a local element under the Kummer map only when we know it to relative precision at least $2v(11)+2$. This is enough, since $1+\varpi^{m}\OO_l\subseteq l^{\times 11}$ for $m>11v(11)/10$.

GRH was used only to find the generators of the groups $F(S_F,11)$ and of the groups of $S$-units of the degree $30$ subfields of $B$. As explained in the proofs of \Cref{prop:odd_selmer,prop:even_selmer}, these generators are then shown to be correct unconditionally, using \Cref{lem:class_groups}.

The first version of the proof and of the computations was done with different code, which is archived in the repository. We have rerun all of these computations with Magma V2.30-1 and obtained the same results. Independently of them, we have recomputed the sieve of \Cref{prop:sieve} with a different implementation. In the first version the functions $f_m$ were recomputed over each residue field and the residue classes modulo $4356$ were lifted one prime at a time, while in \githubbare{code/sieve_bruteforce.m} we reduce the functions $f_m$ computed over $K$ and run through all the residue classes modulo $4356$. We have also recomputed the Selmer groups of \Cref{prop:even_selmer} using only the standard Magma intrinsics, while the first version used a modified copy of Magma's implementation of descent on cyclic covers \cite{Schaefer98}. Both computations of the even Selmer groups give the same dimensions $5,5,4,4$. The Selmer groups of \Cref{prop:odd_selmer} were computed only once, with the code \githubbare{code/odd_selmer.m}, but with two different precisions.

We also ran the following supplementary checks, which the proofs do not need. For $n_0\in\{-1,1,3\}$ and $n=n_0+4356$ and $n=n_0+11\cdot 4356$ we computed the solutions $w$ of \eqref{eq:descent} in the completions of $K$, and checked that the valuations of $X(P)-a$ and the leading vectors after the divisions by $\lambda$ in the proof of \Cref{prop:odd} are as predicted (see \githubbare{code/odd_depth_examples.m}). We checked that the points $[P_0-\infty]$ have infinite order (see \githubbare{code/nontorsion.m}).

\bibliographystyle{siam}
\bibliography{refs}

\end{document}